\documentclass[11pt,a4paper]{article}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=29mm]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Siyuan Li},pdftitle={Conditional negative correlation for incomplete blocks in determinantal processes}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\calB}{\mathcal B}
\newcommand{\calD}{\mathcal D}
\newcommand{\calJ}{\mathcal J}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Prob}{\mathbb P}

\title{Conditional negative correlation for incomplete blocks in determinantal processes}
\author{Siyuan Li}
\date{}
\begin{document}
\maketitle

\begin{abstract}
We prove Goldman's conjecture on conditioning a finite determinantal
process to omit at least one point from each of several disjoint
blocks. Under this conditioning, the events that two further disjoint
blocks are incomplete have nonpositive covariance. We prove a matrix
inequality for alternating sums of principal minors on a domain that
extends beyond positive contractions. This extension permits a
rank-one update of a Schur complement. Applying the resulting estimate
one coordinate at a time gives the inequality for blocks of arbitrary
size.
\end{abstract}

\section{The conjecture}

For a random subset $\phi$ of a finite set $E$, write
$D_A=\{A\not\subseteq\phi\}$ for the event that $A$ is incomplete.
For a matrix $K$ on $E$ let $K[S]$ denote its principal submatrix
on $S$, with $\det K[\varnothing]=1$.

\begin{theorem}\label{thm:main}
Suppose $K$ is a complex Hermitian positive semidefinite matrix and
\begin{equation}\label{eq:inclusion}
 \Prob(S\subseteq\phi)=\det K[S]\qquad (S\subseteq E).
\end{equation}
Let $A,A_1,\ldots,A_n$ be pairwise disjoint subsets of $E$, where
$n\ge2$. Put $C_j=\bigcap_{i=1}^j D_{A_i}$. If $\Prob(C_n)>0$, then
\[
 \Prob(D_A\mid C_n)\le \Prob(D_A\mid C_{n-1}).
\]
\end{theorem}

Equivalently, under the law conditioned on $C_{n-1}$, the indicators
of $D_A$ and $D_{A_n}$ have nonpositive covariance. The distinction
between a point and a block matters here. Conditioning on the absence
of a specified point preserves the determinantal property. Conditioning
on the absence of \emph{some} point of a block need not do so
\cite[Example~1]{GoldmanCS}.

Theorem~\ref{thm:main} proves Conjecture~1 of Goldman~\cite[eq.~(5)]{Goldman}.
Goldman also studied the cases $n=2,3$ over the reals
in~\cite{GoldmanCS}. The conjecture concerns a projection process
given by a complex $N\times p$ matrix $Z$ with $1<p<N$ and $Z^*Z=I_p$. The
probability of a $p$-set $T$ is $|\det Z_T|^2$, where $Z_T$
consists of the rows indexed by $T$. For diagonal $D$ with entries
$d_i$, Cauchy--Binet gives
\[
 \sum_{|T|=p}|\det Z_T|^2\prod_{i\in T}(1+d_i)
 =\det(I_p+Z^*DZ)=\det(I_N+DZZ^*).
\]
Comparison of the coefficients of $\prod_{i\in S}d_i$ gives
\eqref{eq:inclusion} for $K=ZZ^*$.

We keep the original kernel and express the probability of the
conditioning event as an alternating sum of minors. For a point $x$
outside the blocks, the conditional inclusion probability is $K_{xx}$
minus a logarithmic derivative of this sum in a direction determined
by column $x$ (Section~5). We show that adding a block can only
decrease the derivative. The key is to control the change in a mixed
second derivative as we remove one coordinate at a time from a minor.

\section{Alternating sums of principal minors}

Let $\calB$ be a family of disjoint nonempty blocks of indices. Some
indices may lie outside all blocks. Define
\[
 q_{\calB}(K)=\sum_{\calJ\subseteq\calB}(-1)^{|\calJ|}
   \det K\bigl[\textstyle\bigcup\calJ\bigr],
 \qquad
 \calD_{\calB}=\{K\succ0:q_{\calJ}(K)>0
                 \text{ for every }\calJ\subseteq\calB\}.
\]
Here $\succ0$ denotes positive definiteness and the matrices are
Hermitian. We impose no upper bound on $K$ in $\calD_{\calB}$.
In particular $q_{\varnothing}=1$.

For a real polynomial $F$ of a Hermitian matrix, write $D_u$ for
differentiation in the direction $uu^*$, with $u$ any complex column.
Where $F\ne0$, put
\[
 g_F(u)=\frac{D_uF}{F},\qquad
 \lambda_F(u,v)=g_F(u)g_F(v)-\frac{D_uD_v F}{F}.
\]
These are the first and negative mixed second derivatives of
$\log|F|$. All polynomials used below are linear combinations of
principal minors, hence affine along any rank-one direction.
We call $\lambda_F(u,v)\ge0$ for all $u,v$ the Rayleigh inequalities
at the given matrix.

\begin{theorem}\label{thm:matrix}
If $K\in\calD_{\calB}$, then for all columns $u,v$ and all
$\calJ\subseteq\calB$,
\begin{equation}\label{eq:matrix}
 g_{q_{\calB}}(u)\le g_{q_{\calJ}}(u)\le0,\qquad
 \lambda_{q_{\calB}}(u,v)\ge0.
\end{equation}
Also $0\prec K'\preceq K$ implies $K'\in\calD_{\calB}$.
\end{theorem}

We will use the following elementary identity. At a fixed matrix let
$F_1,F_2$ and $H=F_1+tF_2$ have nonzero values. Set
$p=tF_2/H$ and $d_u=g_{F_1}(u)-g_{F_2}(u)$. Direct substitution gives
\begin{align}
 g_H(u)&=(1-p)g_{F_1}(u)+p g_{F_2}(u),\notag\\
 \lambda_H(u,v)&=(1-p)\lambda_{F_1}(u,v)+p\lambda_{F_2}(u,v)
                 -p(1-p)d_ud_v.\label{eq:mix}
\end{align}
Here $t$ is constant when differentiating. The identity holds for all
real $p$ arising this way, including $p>1$.

\section{Forcing and releasing coordinates}

Fix a family $\calB$ and a set $R$ disjoint from its blocks. Define
\[
 F_R(K)=\sum_{\calJ\subseteq\calB}(-1)^{|\calJ|}
       \det K\bigl[R\cup\textstyle\bigcup\calJ\bigr].
\]
For a process satisfying \eqref{eq:inclusion}, $F_R$ is the probability
that all of $R$ is present and every block of $\calB$ is incomplete.
In particular $F_\varnothing=q_{\calB}$. For nonempty $R$, adding it as a new block
replaces $q_{\calB}$ by $q_{\calB}-F_R$. To compare these polynomials
we will pass from $F_R$ to $F_\varnothing$ by dropping the requirement
that a given coordinate be present, one coordinate at a time. Write a matrix with $R$ first as
\[
 K=\begin{pmatrix}A&X\\X^*&B\end{pmatrix},
 \qquad C=B-X^*A^{-1}X
\]
when $A$ is invertible. The blocks of $\calB$ are among the indices
of $B$. By the Schur determinant formula,
\begin{equation}\label{eq:schur}
 F_R(K)=\det A\, q_{\calB}(C).
\end{equation}

\begin{lemma}\label{lem:transfer}
Suppose $A$ is invertible Hermitian, $C\in\calD_{\calB}$, and
$q_{\calB}$ satisfies the Rayleigh inequalities at $C$.
Then $F_R$ satisfies the Rayleigh inequalities at $K$.
\end{lemma}
\begin{proof}
For a two-column matrix $L=[u\ v]$ and a Hermitian $2\times2$
variable $J$, consider
\[
 \frac{F_R(K+LJL^*)}{F_R(K)}
    =1+\tr(MJ)+b\det J .
\]
Indeed, every matrix $K[S]$ occurring in $F_R$ is invertible by
\eqref{eq:schur} applied to its indices. Its contribution, divided
by its own determinant, is
$\det(I_2+Q_S J)$ with $Q_S=L_S^*K[S]^{-1}L_S$, where $L_S$
denotes the restriction to the rows in $S$. This follows from
$\det(I+UV)=\det(I+VU)$. Thus $M$ and $b$ are the respective
averages of $Q_S$ and $\det Q_S$ with real weights
$(-1)^{|\calJ|}\det K[S]/F_R(K)$, where $S=R\cup\bigcup\calJ$.
The weights sum to one and may have either sign.

The Rayleigh inequality for $u,v$ is $M_{11}M_{22}\ge b$.
For all pairs of columns it is equivalent to $\det M\ge b$ for every
$L$. In one direction $\det M\le M_{11}M_{22}$, and in the other
one can replace $L$ by $LU$ for a unitary $U$ diagonalizing $M$.
This changes $M$ to $U^*MU$ and leaves $b$ unchanged.

Split $L$ into rows $L_R,L_{R^c}$ and put
$V=L_{R^c}-X^*A^{-1}L_R$. Block elimination gives, for
$T=\bigcup\calJ$,
\[
 Q_S=L_R^*A^{-1}L_R+V_T^*C[T]^{-1}V_T ,
\]
with zero second term for $T=\varnothing$. The weights coincide
with those for $q_{\calB}$ at $C$, by cancellation of $\det A$.
Adding the same matrix to every $Q_S$ does not change $\det M-b$,
since the determinant in dimension two is quadratic and the weights
sum to one. Hence $\det M-b$ is the corresponding difference for
$q_{\calB}$ at $C$ with columns $V$. It is nonnegative by hypothesis.
\end{proof}

The next estimate uses Lemma~\ref{lem:transfer} with an indefinite
matrix. For a function on the remaining indices, directions on the
full index set are always restricted to those indices.

\begin{lemma}\label{lem:release}
Assume Theorem~\ref{thm:matrix} holds for $\calB$ and all its
subfamilies in every ambient dimension. Let $K\in\calD_{\calB}$,
let $R$ be disjoint from the blocks, and let $j\in R$. Write
$F=F_R$ and $f=F_{R\setminus\{j\}}$. Then $F,f>0$ at $K$ and
$d_u=g_F(u)-g_f(u)\ge0$ for every $u$. Moreover,
\begin{equation}\label{eq:release}
 \sqrt{\lambda_F(u,v)}
 \le\sqrt{\lambda_f(u,v)}+\sqrt{d_ud_v}.
\end{equation}
\end{lemma}
\begin{proof}
For any set of forced coordinates, the corresponding $B$ lies in
$\calD_{\calB}$. Since $0\prec C\preceq B$, downward closure gives
$C\in\calD_{\calB}$. Thus \eqref{eq:schur} and
Lemma~\ref{lem:transfer} give positivity and the Rayleigh
inequalities for $F$ and $f$, with the empty set covered directly
by hypothesis. Let $e$ be the coordinate vector at $j$. Expansion
in the $j$th diagonal entry gives the polynomial identity
\begin{equation}\label{eq:pencil}
 F(K+tee^*)=F(K)+t f(K).
\end{equation}
Consequently $c=g_F(e)=f/F>0$ and
$\lambda_F(u,e)=c\,d_u$, proving $d_u\ge0$.

To bound $\lambda_F$ from above using \eqref{eq:mix}, we want
its coefficient $1-p$ to be negative. This explains why we go
beyond convex combinations. We show that for \emph{every} $p>1$
the polynomial $F+t f$
satisfies the Rayleigh inequalities at $K$ for
\[
 s=p/c,\qquad t=s/(1-cs).
\]
Note that $t<0$ and $t f/(F+t f)=p$. Let $a=e_R^*A^{-1}e_R$
and $w=X^*A^{-1}e_R$, using the decomposition for $R$.
For $1+at\ne0$, the updated leading block $A_t=A+t e_Re_R^*$
has determinant $\det A\,(1+at)$, and its Schur complement is
\[
 C_t=C+\frac{t}{1+at}ww^* .
\]
The inverse used here is
$A_t^{-1}=A^{-1}-t A^{-1}e_Re_R^*A^{-1}/(1+at)$.
Applying \eqref{eq:schur} near $t=0$ gives
$c=a+b$, where $b=g_{q_{\calB}}(w)$ at $C$. By hypothesis $b\le0$,
so for the chosen $t$,
\[
 1+at=\frac{1-bs}{1-cs}\ne0,\qquad
 C_t=C+\frac{s}{1-bs}ww^* .
\]
For each $\calJ\subseteq\calB$, rank-one affinity and
\eqref{eq:matrix} for the smaller problem give
\[
 \frac{q_{\calJ}(C_t)}{q_{\calJ}(C)}
 =1+\frac{s}{1-bs}g_{q_{\calJ}}(w)
 \ge 1+\frac{s b}{1-bs}=\frac1{1-bs}>0 .
\]
Thus $C_t\in\calD_{\calB}$, since it is also positive definite.
Lemma~\ref{lem:transfer} at $K+tee^*$ proves the claim by
\eqref{eq:pencil}. This is where allowing matrices above the usual
contraction bound is useful.

By \eqref{eq:mix} the claim gives
\[
 \lambda_F(u,v)\le\frac{p}{p-1}\lambda_f(u,v)+p\,d_ud_v
 \qquad (p>1).
\]
For $x,y\ge0$ the infimum of $(1+1/r)x+(1+r)y$ over $r>0$
is $(\sqrt x+\sqrt y)^2$, including the cases $xy=0$ by limits.
Taking $r=p-1$ gives \eqref{eq:release}.
\end{proof}

\section{Induction on the number of blocks}

\begin{proof}[Proof of Theorem~\ref{thm:matrix}]
For the empty family the polynomial is $1$. Suppose the assertions
hold for all families of at most $m$ blocks. Take a family of $m+1$
blocks, distinguish any one of them as $R$, and write $\calB$ for
the other $m$. At a matrix in $\calD_{\calB\cup\{R\}}$, put
\[
 Q=q_{\calB\cup\{R\}},\qquad f=q_{\calB},\qquad F=F_R.
\]
Splitting the alternating sum according to $R$ gives $Q=f-F$.
In particular $0<F<f$ by the preceding lemma and the domain
assumption.

Release all the coordinates of $R$ one by one. At each step the
difference of the two $g$ values in any direction is nonnegative.
Their sum telescopes to $d_u=g_F(u)-g_f(u)$. Summing
\eqref{eq:release} and applying Cauchy--Schwarz to the sum of square
roots of products yields
\begin{equation}\label{eq:telescope}
 d_u\ge0,\qquad
 \sqrt{\lambda_F(u,v)}\le\sqrt{\lambda_f(u,v)}+\sqrt{d_ud_v}.
\end{equation}
Let $\rho=f/F>1$. Formula~\eqref{eq:mix} for the difference gives
\begin{align*}
 g_Q(u)&=g_f(u)-\frac{d_u}{\rho-1},\\
 \lambda_Q(u,v)
 &=\frac{\rho\lambda_f(u,v)-\lambda_F(u,v)}{\rho-1}
      +\frac{\rho\,d_ud_v}{(\rho-1)^2}.
\end{align*}
The first line gives $g_Q\le g_f$. Since the distinguished block
was arbitrary, the induction hypothesis gives the entire ordering
in \eqref{eq:matrix}. The second line is nonnegative because
\eqref{eq:telescope} and Cauchy--Schwarz imply
\[
 \lambda_F(u,v)\le
 \rho\lambda_f(u,v)+\frac{\rho}{\rho-1}d_ud_v.
\]

Finally, if $0\prec K'\preceq K$, decompose $K-K'$ into a sum of
positive rank-one matrices and subtract them successively from $K$.
Every intermediate matrix dominates $K'$. At each subtraction the
value of every subfamily polynomial is nondecreasing by rank-one
affinity and the sign of its logarithmic derivative at the preceding
matrix. This proves downward closure and completes the induction.
\end{proof}

\section{From a single point to a block}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $\calB=\{A_1,\ldots,A_n\}$ and
$\calB'=\{A_1,\ldots,A_{n-1}\}$. All these blocks are nonempty by
$\Prob(C_n)>0$. For $\calJ\subseteq\calB$, let $C(\calJ)$ be the
event that every block in $\calJ$ is incomplete. Inclusion--exclusion
and \eqref{eq:inclusion} give
\[
 \Prob(C(\calJ))=q_{\calJ}(K)\ge\Prob(C_n)>0.
\]
The derivative ordering in \eqref{eq:matrix} extends to any positive
semidefinite $K$ with these strict positivity conditions. Indeed,
$K+\varepsilon I$ belongs to $\calD_{\calB}$ for all sufficiently
small $\varepsilon>0$ by continuity, and the derivatives are ratios
of polynomials with nonzero denominators at $K$.

Take a point $x$ outside the blocks and write $u=K_{\cdot,x}$
for the $x$th column. For $S$ contained in the union of the blocks,
expansion of a bordered determinant gives
\[
 \det K[S\cup\{x\}]
 =K_{xx}\det K[S]-D_u\det K[S].
\]
For an invertible $K[S]$ this is the Schur formula and the matrix
determinant lemma. The identity extends by continuity and also holds
for $S=\varnothing$. Sum over unions of blocks with alternating signs
and divide by $q_{\calJ}(K)$ to obtain
\[
 \Prob(x\in\phi\mid C(\calJ))=K_{xx}-g_{q_{\calJ}}(u).
\]
Taking $\calJ=\calB$ and $\calJ=\calB'$ gives
$\Prob(x\in\phi\mid C_n)\ge\Prob(x\in\phi\mid C_{n-1})$.

We now condition on the \emph{presence} of successive points, as in
\cite[Proposition~1]{GoldmanCS}. If
$\Prob(A\subseteq\phi\mid C_{n-1})=0$, the theorem is immediate.
Otherwise order the points of $A$ arbitrarily. For each prefix $S$
of this order, $\Prob(S\subseteq\phi,C_{n-1})>0$. Conditional on
$S\subseteq\phi$, the remaining process still satisfies
\eqref{eq:inclusion}, with the positive semidefinite Schur complement
of $K[S]$ as kernel. Indeed $\det K[S]>0$, and the new inclusion
probability for any $T$ outside $S$ is
$\det K[S\cup T]/\det K[S]$.

Starting with the empty prefix, apply the single-point comparison to
the next point in this conditional process. At each step the probability
of that point under $C_n$ is at least its strictly positive probability
under $C_{n-1}$, so $\Prob(S\subseteq\phi,C_n)>0$ continues to hold
for the enlarged prefix. Multiplying these comparisons gives
$\Prob(A\subseteq\phi\mid C_n)\ge\Prob(A\subseteq\phi\mid C_{n-1})$.
Taking complements proves the assertion, including the empty block
by the empty product convention.
\end{proof}

\section*{Verification}
The proof above is self-contained. The accompanying repository
describes the scope and build instructions for the Lean~4 development.

\paragraph{AI disclosure.}
Siyuan Li set the research goals and acceptance criteria.
OpenAI Codex with GPT models developed all proofs, wrote the manuscript
and the Lean code, and conducted the internal reviews.
There has been no independent human verification.

\end{document}